\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\title[Fluctuations of common subsequences]{Linear variance and point masses for longest common subsequences of two iid words with the same finite law}
\author{Ian D'Ambrosio}
\hypersetup{pdfauthor={Ian D'Ambrosio},pdftitle={Linear variance and point masses for longest common subsequences of two iid words with the same finite law}}
\date{December 27, 2026}
\makeatletter
\let\standardauthors\@setauthors
\renewcommand{\@setauthors}{\standardauthors
  \begingroup\centering\small Nth Research Collective\par\endgroup}
\makeatother
\begin{document}
\begin{abstract}
For two independent words of length $n$ with iid letters of any common
nondegenerate finite law, the longest common subsequence length has
variance of order $n$ and largest point mass of order $n^{-1/2}$.
The same holds for unit edit distance. Deng recently claimed linear
variance for fair binary words. We extend his method to general common laws.
We bound the probability of every interval of width $w$ by
$C(1+w)/\sqrt n$, also for the conditional mean given either word.
The proof compares the score before and after inserting a constant run
in place of a random block. We control failures of this comparison
on a neighborhood of the score event itself.
\end{abstract}
\maketitle

\section{What can one score value weigh?}
Suppose the two words consist of independent fair coin tosses.
How likely is it that their longest common subsequence has exactly
the length we predict before seeing either word? A linear variance
does not answer this question. Two values a distance $\sqrt n$ apart
can share all the mass. We show that even the best guess succeeds
only with probability of order $1/\sqrt n$.

Deng~\cite{Deng} claims linear variance for equal-length fair binary
words, including the variance of the conditional mean given one word.
We build on his block replacements and comparison of competing alignments.
We treat arbitrary common laws and bound the mass of short intervals.
Xu~\cite{Xu} studies the boundary of the length range for uniform letters
and claims the quadratic deficit coefficient $(s+1)/(4(s-1))$ and the
Bukh--Dong conjecture~\cite[p.~2]{BD}. We make no claim to either result.
Our estimates stay strictly inside that range.

Let $X$ and $Y$ have lengths $m$ and $n$. All $N=m+n$ letters are
independent with law $\mu$ on its support $\mathcal A$ of size $2\le s<\infty$.
Fix $0\le\beta<1$ and a compact interval $K\subset(1/s,s)$.
Assume $n/m\in K$. An alignment pairs positions in strictly increasing
order in both words. A pair scores one for equality and $\beta$ otherwise.
Unpaired positions score zero. Write $F=F(X,Y)$ for the maximum total.

\begin{theorem}\label{thm:main}
For each $Z\in\{F,\E(F\mid X),\E(F\mid Y)\}$ and every $w\ge0$,
\begin{equation}\label{eq:interval}
 Q_Z(w):=\sup_{z\in\mathbb R}\Prob\{z\le Z\le z+w\}
 \le C(1+w)N^{-1/2}.
\end{equation}
For every fixed $q>0$, as $N\to\infty$,
\[
 \E|Z-\E Z|^q\asymp_q N^{q/2}.
\]
For the longest common subsequence length and the unit edit distance,
each denoted in turn by $L$, we have
\[
 \Var L\asymp N,\qquad \max_{j\in\mathbb Z}\Prob\{L=j\}\asymp N^{-1/2}.
\]
Constants can depend on $\mu,\beta,K$.
\end{theorem}

At $\beta=0$ the matching pairs alone give a common subsequence.
For unit insertion and deletion costs and substitution cost $c>0$,
take $c'=\min(c,2)$ and $\beta=1-c'/2$. The edit distance equals $N-2F$.
Indeed an alignment with $u$ equal and $v$ unequal pairs costs
$N-2(u+v)+c'v$, using deletion and insertion instead of any substitution
that costs more than two.
Conversely the original letters that survive an edit script give ordered
pairs. Each unequal survivor needs a substitution, and each unpaired
position needs a deletion or insertion. Thus minimizing the cost gives the identity.
Unit edit distance corresponds to $\beta=1/2$.
The case of different letter laws remains open here.

\begin{theorem}\label{thm:probe}
Fix $0<\delta\le1$. There are $a,b>0$ such that for all sufficiently
large $N$, any randomized adaptive estimate $T$ with
$\Prob\{|F-T|\le a\sqrt N\}\ge\delta$ needs at least $bN$ expected
letter probes in each word, even with the other word given for free.
The algorithm learns letters of the charged word only by querying positions.
Computation is free. The probability and expectation include the independent random tape.
\end{theorem}

Thus error $o(\sqrt N)$ at fixed positive success probability requires
linear expected work in letter probes. Reading both words suffices.

\subsection{Earlier results and the proof strategy}
For equal lengths write $L_n$ for the longest common subsequence length.
Steele~\cite[p.~731]{St} attributes a prediction of variance $o(n^{2/3})$
to the simulations of Chv\'atal and Sankoff. We follow the fair binary
interpretation in Lember and Matzinger~\cite{LM}. This account relies on
those later reports. We could not check the original 1975 wording.
Steele~\cite[p.~732]{St} writes that ``it is proved that
$\operatorname{Var} L_n=O(n)$.'' His Corollary~1 permits iid pairs
of observations. Steele~\cite{St86} later sharpened the bound.
Waterman~\cite[p.~385]{Wa} discusses three simulations, including
binary letters with $0<\Prob(A)=1-\Prob(B)<1$. He writes:
``Certainly $\operatorname{Var}(S_n)$ looks linear in $n$ for all three cases.''
This observation differs from a conjecture quantified over all common laws.

Houdr\'e and I\c{s}lak~\cite{HI} assume a linear variance lower bound
in their central limit theorem for LCS. Lember, Matzinger and Torres~\cite{LMT}
give a general method for lower bounds based on the gain from a random change.
Lember and Matzinger~\cite{LM} proved linear variance for sufficiently
biased binary words. Houdr\'e and Ma~\cite{Ma} obtained moment lower
bounds for finite laws with one sufficiently dominant letter.
Gong, Houdr\'e and Lember~\cite{GHL} treated generalized moments,
including biased binary words. For fair bits Houdr\'e and Matzinger~\cite{HM}
proved linear variance with one match weight sufficiently larger than
the other. That score differs from the ordinary subsequence length.
Special unequal laws also admit results, including the extra-letter
models of Bonetto and Matzinger~\cite{BM} and Houdr\'e and Liu~\cite{HL}.

Among the works we examined, we found no earlier statement of the
interval estimate in this generality.
The proof uses Deng's comparisons of competing paths and repeated visits
to columns. The extra requirement is to control failures on the scale of
the event being measured. Section~2 reduces both theorems to a single
block replacement estimate. Section~3 bounds the cost of changing the
block length. Section~4 constructs a pair of words with an unusually high
score but little mutual information. Section~5 uses that pair to limit
the number of possible starting positions opposite the block. Section~6
projects away the letters at each such position before testing for a defect.

\section{From a local change to an interval bound}
Choose a least likely letter $a_*$ and put $p=\mu(a_*)$.
For each $0\le i\le m-t$, replace $X_{i+1},\ldots,X_{i+t}$ by $a_*^t$.
Call this operation planting. A subscript $i$ on a statistic denotes
its value after planting. For example, at $\beta=0$, planting $00$ at
$i=1$ in $X=Y=0110$ lowers the score from four to two.
For $X=Y=0000$ the same operation changes nothing.
We must allow failures even on events that force all the letters.

Write $E^{[r]}$ for the set of input pairs within total unit edit
distance $r$ of some pair in $E$, keeping the original lengths at the
two endpoints. Each edit changes $F$ by at most one: discard a pair
using the affected letter if necessary. The same bound holds for
the conditional means at fixed lengths by averaging over the other word.

\begin{proposition}[Planting]\label{prop:plant}
There are $0<\kappa\le1$, $A<\infty$ and $\epsilon_t\to0$ such that,
with $M=m-t+1$ and $b_i=\ind_{\{F-F_i<\kappa t\}}$,
\begin{equation}\label{eq:plant}
 \frac1M\E\left[\ind_E\sum_i b_i\right]
 \le \epsilon_t\Prob(E^{[At]})+O_t(N^{-1}).
\end{equation}
This holds for every event $E$, for all sufficiently large integers $t$
and then all sufficiently large $N$ depending on $t$.
\end{proposition}

The enlargement matters. A bound with just $\epsilon_t$ in place of
the first term gives a fixed error, larger than the atoms we seek to bound.
Instead, we will cover the enlarged score interval by a fixed number
of intervals of the original width.

For any bounded statistic $W$, planting gives the original law conditional
on the indicated run. Consequently
\begin{equation}\label{eq:identity}
 \E\sum_i(W-W_i)=\E[WH],\qquad
 H=\sum_i\left(1-p^{-t}\ind_{\{X_{i+1}\cdots X_{i+t}=a_*^t\}}\right).
\end{equation}
The summands have mean zero, second moment $p^{-t}-1$, and zero covariance
at separations at least $t$. Thus $\E H^2\le 2tMp^{-t}$ by Cauchy--Schwarz.

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:plant}]
Take $Z=F$ or $Z=\E(F\mid X)$ and put $e_i=b_i$ or $e_i=\E(b_i\mid X)$,
respectively. Averaging over the same $Y$ before and after planting gives
\[
 |Z-Z_i|\le t,\qquad Z-Z_i\ge\kappa t-2te_i.
\]
For an interval $I=[z,z+w]$ let $I_r=[z-r,z+w+r]$.
Let $R(x)$ be the length of $I_t\cap(-\infty,x]$. On $I$ the entire
displacement lies in the region of slope one. Outside $I_{2t}$ it
does not affect $R$. Monotonicity and unit Lipschitz continuity give
\[
 R(Z)-R(Z_i)\ge\kappa t\ind_{\{Z\in I\}}-2te_i\ind_{\{Z\in I_{2t}\}}.
\]
In expectation against the last indicator, $e_i$ can be replaced by $b_i$:
in the projection case the indicator depends only on $X$.
Apply \eqref{eq:identity} to $R(Z)$ and \eqref{eq:plant} to $\{Z\in I_{2t}\}$.
Since $M\asymp N$ for fixed $t$ and large $N$, division by $Mt$ yields
\[
 \kappa Q_Z(w)\le C_t(w+2t)N^{-1/2}
 +2\epsilon_t Q_Z(w+2(A+2)t)+O_t(N^{-1}).
\]
Set $w=t$. At most $\lceil 2A+5\rceil$ intervals of width $t$ cover
the longer interval. Fix $t$ so that twice this number times $\epsilon_t$
is less than $\kappa/2$. Absorption gives $Q_Z(t)=O(N^{-1/2})$.
At most $1+w/t$ intervals of width $t$ suffice for general $w$, including zero.
Swap the words and invert the ratio interval for $\E(F\mid Y)$.
Increase the constant to cover bounded $N$.

For small fixed $c>0$, \eqref{eq:interval} leaves at least half the mass
outside $[\E Z-c\sqrt N,\E Z+c\sqrt N]$ for large $N$.
This proves the moment lower bounds. For the upper bounds expose the
letters successively. Each conditional expectation increment has conditional
mean zero and lies in an interval of length at most one by letter sensitivity.
Its conditional log moment generating function has second derivative at most
$1/4$: this derivative is the variance under exponential tilting, bounded
by the mean square distance from the interval midpoint.
Integrating twice from zero and iterating gives
$\E\exp(\lambda(Z-\E Z))\le\exp(N\lambda^2/8)$.
Markov's inequality with $\lambda=\pm4u/N$ gives a two-sided tail
$2\exp(-2u^2/N)$ for deviations at least $u>0$.
Integrating against $qu^{q-1}\,du$ proves the upper bounds.
For either integer score, an interval of length $O(\sqrt N)$ therefore
carries at least half the mass. One integer carries $\gg N^{-1/2}$,
and \eqref{eq:interval} at zero gives the opposite bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:probe} given Proposition~\ref{prop:plant}]
Give $Y$ for free. Write $D_i$ for the indicator that the algorithm
reads any position in block $i$ and $Q$ for the number of probes in $X$.
Fix the tape. The decision to enter block $i$ does not depend on its
contents before the first such probe. Hence planting preserves $D_i$,
and preserves $T$ if $D_i=0$.

Use the ramp above for $I=[-w,w]$. Apply the individual identities in
\eqref{eq:identity} to $(1-D_i)R(F-T)$ and sum them.
On the right only untouched blocks contribute to $H$. Conditional on
the tape, $Y$ and the transcript, all unread letters remain independent
with law $\mu$, since only the answers at read positions constrain the input.
The same second moment bound applies to this restricted sum, even though
the ramp need not be fixed. On the left at most $tQ$ blocks are touched.
Use the ramp inequality on untouched blocks, discard the restriction
on the error term, and apply \eqref{eq:plant} to the whole space.
After averaging over the tape we obtain
\[
 \kappa\Prob\{|F-T|\le w\}\le C_t(w+t)N^{-1/2}
 +\kappa t\E Q/M+2\epsilon_t+O_t(N^{-1}).
\]
First fix $t$ so that $2\epsilon_t<\kappa\delta/4$.
Then choose $a>0$ so small that at $w=a\sqrt N$ the first term is
below $\kappa\delta/3$ for large $N$. The claim follows since $M\asymp N$.
Interchange the words and take the smaller constants for the two bounds.
\end{proof}
\section{The cost of changing a block length}
An alignment is a lattice path from $(0,0)$ to $(m,n)$ with unit
horizontal, vertical and northeast steps. Only northeast steps score.
Planting can change the optimal path. In particular, the path can
choose how much of $Y$ to use against the constant run.
We first rule out very short and very long pieces by comparing the
value of a fresh block at three lengths. For intermediate lengths we
will need to count possible starting rows.

\subsection{The shape of the mean}
Write $M(x,y)$ for the expected score at integer lengths $x,y$.
This two-argument notation is distinct from the number $M$ of starts.
Concatenation gives superadditivity. Thus for integers $x,y\ge0$,
\[
 G(x,y)=\lim_{j\to\infty}j^{-1}M(jx,jy)
 =\sup_{j\ge1}j^{-1}M(jx,jy).
\]
Indeed, tile a large multiple by copies of any fixed multiple and
discard the remainder. Taking subsequences gives integer homogeneity,
so division extends $G$ to rational points. Both $M$ and $G$ are
nondecreasing and separately 1-Lipschitz by deletion of letters.
Thus $G$ extends continuously to the closed quadrant. Homogeneity and
superadditivity imply concavity. Uniformly as $x+y\to\infty$,
\begin{equation}\label{eq:shape}
 M(x,y)=G(x,y)+o(x+y).
\end{equation}
To see this, take a finite rational net on $x+y=1$. Approximate each
integer pair by the largest integer multiple of the nearest net ray's
primitive vector with total length at most $x+y$. The relative $\ell^1$
error is at most the mesh plus the largest denominator divided by $x+y$.
Apply convergence on these finitely many rays, then shrink the mesh.

\begin{lemma}\label{lem:edge}
We have $G(1,r)=\min(1,r)$ outside $(1/s,s)$ and strict inequality
inside. Moreover $1-G(1,s-z)=o(z)$ as $z\downarrow0$.
\end{lemma}
\begin{proof}
Greedily match successive letters of the first word in an infinite second
word. The waiting times are independent copies of $T$, geometric with
parameter $\mu(a)$ given target $a$, counting the success. Indeed the
unread letters remain fresh after each match. Thus $\E T=s$ and $T$
has finite variance. For $r>s$ the whole word fits with probability
tending to one by Chebyshev's inequality. Use continuity and symmetry.

If $1\le r\le s-\eta$ for fixed $\eta>0$, a score at least
$(1-\varepsilon)m$ requires at least $m-j$ exact matches, where
$j=\lfloor\varepsilon m/(1-\beta)\rfloor$. For any fixed $m-j$
positions greedy matching uses the least possible length. The probability
that they fit is at most
$\exp(urm)(\E e^{-uT})^{m-j}$ for $u>0$.
Since $\log\E e^{-uT}=-su+O(u^2)$, first choose $u$ small, then
$\varepsilon$ small. The resulting exponential decay dominates
$\binom mj\le(em/j)^j$ (one choice for $j=0$). This proves the strict
gap, also for smaller ratios by symmetry.

For tangency, take distinct letters $a,b$. Greedily embed successive
blocks of $k+1$ letters with one exception. When the target is $ab^k$
and the next $k$ stream letters are $b^k$, skip $a$ and consume only
those $k$ letters. The test never looks past the consumed stream,
since ordinary matching consumes at least $k+1$ letters. Hence successive
blocks have independent, identically distributed costs and rewards.
On this exception ordinary consumption has conditional mean
$k+1/\mu(a)+k/\mu(b)$. If the exception has probability $P_k$,
the mean saving per target letter is
\[
 z_k=P_k\frac{1/\mu(a)+k/\mu(b)}{k+1}\ge P_k>0.
\]
The loss per letter is $P_k/(k+1)$. At any ratio above $s-z_k$ the
blocks fit with probability tending to one by the same variance argument.
Continuity gives $1-G(1,s-z_k)\le z_k/(k+1)$.
Convexity bounds the deficit divided by $z$ by $1/(k+1)$ throughout
$0<z\le z_k$. Let $k$ increase.
\end{proof}

Enlarge $K$ slightly within $(1/s,s)$ to allow bounded changes of length.
At each such slope take a linear upper support $L(x,y)=ux+vy$ to $G$.
Indeed the concave function $G(1,r)$ has a supporting line there:
every left secant slope dominates every right secant slope. Homogeneity
gives $L$. Coordinate increments of either sign put $u,v$ in $[0,1]$.
Strict deficit excludes one, and testing $(1,s)$ and $(s,1)$ excludes
zero. No such plane touches at $(1,s)$: moving inward lowers the plane
by $vz$ but lowers $G$ by $o(z)$. Symmetry excludes $(s,1)$ and beyond
these rays the excess increases. On $x+y=1$ the supports and their
contact points form a compact family by continuity. Thus there are
a compact interval $I\subset(1/s,s)$ and $c>0$ such that
\begin{equation}\label{eq:off}
 L(x,y)-G(x,y)\ge c(x+y)\qquad(y/x\notin I),
\end{equation}
including the axes away from the origin. On any compact interior slope
interval the same compactness bounds both coefficients away from zero and one.

\subsection{Sampling an optimal path}
Let $W_q$ denote a fresh word of length $q$ and set $f_q(V)=\E F(W_q,V)$
for a fixed word $V$. Fix a deterministic choice of optimal path for
each input. Cut it at first visits to columns, with the actual endpoints
at the ends of the path. Last visits work as well.

\begin{lemma}\label{lem:sample}
Fix $\rho,\xi>0$. For sufficiently large $k$ and then sufficiently large
$N$, except with probability $O_k(e^{-c_kN})$, the following holds.
For all but $\rho N$ starts of blocks $U$ of length $a\in[k/2,2k]$
in $X$, with $a$ fixed, the corresponding piece $V$ of $Y$ has length
$v$ satisfying
\[
 v/a\in I,\quad |F(U,V)-G(a,v)|\le\xi k,\quad
 |f_k(V)-G(k,v)|\le\xi k.
\]
\end{lemma}
\begin{proof}
Fix an offset modulo $a$. Partition $X$ into full blocks at that offset
and at most two shorter ends. For every ordered partition of $Y$ into
the same number of pieces, allowing empty pieces, sum the absolute
errors in the two comparisons separately. Include the ends in the first
sum with their actual lengths, and omit them in the second.
For either comparison the sum of absolute mean biases is $o_k(1)N+O(k)$
by \eqref{eq:shape}, since all full first lengths are at least $k/2$.
Even if an end uses nearly all of $Y$, both its score and its shape
are bounded by its first length.
For any fixed signs the signed sum of centered errors has unit letter
sensitivity by disjointness. The exponential bound in the proof of
Theorem~\ref{thm:main} therefore applies. For $b$ pieces the number of
choices of partition and signs is at most
$2^b\binom{n+b-1}{b-1}=\exp(O(N\log(2k)/k))$ for $N$ large relative to $k$.
Maximizing over signs gives absolute errors. Thus for any fixed $\zeta>0$
both sums are at most $\zeta N$ simultaneously for all offsets and partitions,
except with exponentially small probability, for large $k$ then large $N$.
Also $|F-G(m,n)|\le\zeta N$ with the same qualification.

On an optimal path each piece is optimal between its endpoints. Hence
the sum of the support excesses is at most $2\zeta N$ since $L(m,n)=G(m,n)$.
By \eqref{eq:off} at most $2\zeta N/(ca)$ full blocks per offset have
slopes outside $I$. At most $2\zeta N/(\xi k)$ fail either accuracy test.
Sum over the $a$ offsets and choose $\zeta$ small enough.
\end{proof}

\subsection{Prices with a local error term}
For the block of length $k$ starting after position $i$, let $B_q$ be
the mean full score after replacing that block by $W_q$, keeping the
exterior and $Y$ fixed. Suppress the index $i$. Choose $\gamma\in(0,1/10)$
so support coefficients lie in $[5\gamma,1-5\gamma]$ on a slightly
larger compact interval than $I$. Put
\[
 d=\lfloor\delta k\rfloor,\quad h=k-d,\quad l=k+d,\quad
 r_-=1/s+\delta^2,\qquad r_+=s-\delta^2.
\]
Choose $\delta>0$ small enough that $v/h\in I$ or $v/l\in I$ implies
that $v/k$ lies in the larger interval. There the upper support at
$(k,v)$ gives
\[
 G(h,v)-G(k,v)\le-5\gamma d,\qquad
 G(l,v)-G(k,v)\le(1-5\gamma)d.
\]
We can also require, for all large $k$,
\begin{equation}\label{eq:ends}
 G(h,v)\ge v-\gamma d\quad(v\le r_-k),\qquad
 G(l,v)\ge l-\gamma d\quad(v\ge\lfloor r_+k\rfloor).
\end{equation}
Indeed at the respective endpoints the ratios $h/v$ and $v/l$ differ
from $s$ by $O(\delta+1/k)$. By Lemma~\ref{lem:edge} the deficits
are $o(\delta)k$ as $\delta\downarrow0$ with $k\ge\delta^{-2}$.
Use unit sensitivity in the first case and monotonicity in the second.

\begin{lemma}\label{lem:price}
Call a start bad if either inequality fails:
\[
 B_h\le F-3\gamma d,\qquad B_l\le F+(1-3\gamma)d.
\]
For any fixed $\tau>0$ also count starts with $|B_k-F|>\tau k$.
If $D$ counts the union, then for every event $E$,
\[
 N^{-1}\E[\ind_E D]\le o_k(1)\Prob(E^{[3k]})+O_k(e^{-c_k N})
\]
for large $k$ and then sufficiently large $N$.
\end{lemma}
\begin{proof}
For $a=h,l$ use the optimal path on the replaced input. On the piece
$V$ across $W_a$ one can substitute an optimal alignment with $W_k$,
keeping the rest. Thus the replaced score minus $B_k$ is at most
$F(W_a,V)-f_k(V)$. Apply Lemma~\ref{lem:sample} with $2\xi k\le\gamma d/2$,
choosing fixed $\xi$ small. On a successful start the upper bound is
at most the corresponding support bound plus $\gamma d/2$. Otherwise
it is at most $2k$. If the conditional failure probability given the
exterior and $Y$ is at most $\gamma d/(8k)$, averaging costs at most
$3\gamma d/8$ more. Hence $B_h-B_k\le-4\gamma d$ or
$B_l-B_k\le(1-4\gamma)d$, respectively.

Multiply each conditional failure probability by $\ind_E$ and integrate.
On $E$ the replaced input lies within $2k$ edits of $E$ at lengths
$(m-k+a,n)$. Drop the original event in favor of this common set.
Each replaced input has the product law at these lengths, and the possible
starts are the same since $(m-k+a)-a=m-k$. Thus summing counts failures
on a single product input. By Lemma~\ref{lem:sample} the normalized sum
is at most $2\rho$ times the probability of the common set plus an
exponentially small error. Delete or append $d$ terminal letters in the
first word, using fresh letters for appending. This restores the original
law and sends the set into $E^{[3k]}$. Divide by $\gamma d/(8k)$, bounded
away from zero. Since $\rho$ was arbitrary this gives the required vanishing
coefficient (choose successively smaller fixed $\rho$ as $k$ increases).

Finally, conditional on the exterior and $Y$, the probability that
$|F-B_k|>\min(\gamma d,\tau k)$ is exponentially small in $k$ by
the letter exposure bound. Restrict to exteriors admitting some completion
in $E$. Every completion then belongs to $E^{[k]}$. This supplies the
remaining error and proves both prices.
\end{proof}
Here is how to use the prices. Suppose a path scores at least $F-u$
and spends a piece $V$ of length $v$ against the block, earning $S$ there.
Keeping the exterior gives
\begin{equation}\label{eq:replace}
 B_q\ge F-u-S+f_q(V).
\end{equation}
Suppose both prices hold, $u\le\gamma d/2$, and
$f_q(V)\ge G(q,v)-\gamma d/2$ for $q=h,l$.
Then $v/k\in J:=[r_-,r_+]$. Indeed for $v<r_-k$ use $S\le v$
and \eqref{eq:ends} to get $B_h\ge F-2\gamma d$.
For $v>r_+k$ use $S\le k$ to get $B_l\ge F+(1-2\gamma)d$.
Both contradict the prices.

\section{A small dependence that increases the score}
The next question concerns a single rectangle. Can two words have
their prescribed product laws, carry very little information about each
other, yet score well above the independent mean? We use Deng's
canonical path and nested thinning construction~\cite{Deng}.
First copy pieces of the second word into the first along an optimal
path. We hide the locations by selecting copies in successively larger
groups. Finally we restore the exact length and law of the first word.

Use natural logarithms. Write $H$ for entropy, $D(P\Vert Q)$ for
$\sum P\log(P/Q)$ and $I(U;V)$ for the divergence from the product
of the marginal laws. We use the chain rule, obtained by factoring joint
probabilities into conditional probabilities. Divergence is nonnegative
by $\log x\le x-1$. Thus a common random operation cannot increase
divergence: adjoining the output leaves divergence unchanged and dropping
the input subtracts a nonnegative conditional divergence.

\begin{lemma}\label{lem:couple}
Given $\eta>0$, there is an arbitrarily small fixed $g>0$ such that
for all sufficiently large $k$ and $v/k\in J$ there is a pair $(U,V)$
with respective laws $\mu^k,\mu^v$ satisfying
\[
 I(U;V)\le\eta gk,\qquad
 \Prob\{F(U,V)<G(k,v)+4gk\}\le e^{-c k}
\]
for some $c>0$ independent of the lengths.
\end{lemma}

\subsection{Edits that preserve the chosen path}
For the construction let $m,n$ denote auxiliary lengths with $n/m$
in a fixed slightly larger compact interior interval than $J$.
All preceding shape and sampling arguments apply on this interval.
Start with independent product words. Choose the lexicographically first
optimal path with diagonal before horizontal before vertical.
Every subpath inherits this rule by substitution. A vertical followed
by a horizontal is impossible, since one diagonal does at least as well.
Equal facing letters force a diagonal: move the first pair involving
either letter to the two facing letters, or add the pair if neither is used.

Three operations preserve this choice, with the indicated change of steps.
\begin{enumerate}
\item Erase a horizontal step and its first-word letter. Any competing
path lifts by inserting the horizontal at first arrival in that column.
The chosen horizontal was at first arrival since no vertical preceded it.
The lift preserves the first differing step and the score.
\item Correct a mismatch by changing its first-word letter. The chosen
path gains $1-\beta$, the maximum gain of any path. A competitor that
ties must already have tied before the change.
\item Convert the first vertical of a run to a match by inserting
the corresponding letter into the first word. The score rises by one.
Every new optimum must match the inserted letter, since deleting it
otherwise loses less than one. Project its match to a vertical.
An earlier competitor would project to an earlier optimum: before the
insertion vertex neither path has consumed the new letter along a common
prefix, and the vertex is the first visit to its column. At that vertex
the proposed diagonal comes first. A later difference follows the same
match in both paths and survives projection.
\end{enumerate}

Set aside the initial and terminal horizontal runs. Each of the $n$
remaining cells consists of a step consuming one letter of $Y$ and all
following horizontal steps up to the next cell. Partition the cells into
blocks of $B$ cells, with $B\mid n$. Write $a$ for a block's first-word
length and $S$ for its score. If $a>0$ there is a diagonal, since a
vertical cannot precede a horizontal. Let $j$ count initial verticals
before that diagonal. To copy the block, erase its horizontals, correct
its mismatches and convert all verticals after its first diagonal from
left to right. Each conversion begins a run. The new first piece is
the last $B-j$ letters of the second piece and earns $B-j$.
Leave empty first pieces unchanged, setting $j=0$ for these.
No original diagonal disappears. The two end runs remain unchanged,
and the chosen path of the output recovers the edited pieces by counting
cells, even when adjacent blocks were copied.

Two estimates explain the gain. At each fixed block index,
\[
 \E j\le\sum_{q\ge1}s(1-p)^q<\infty,
\]
since the first $q$ second-word letters must miss some letter if $j\ge q$.
Also for all large $B$ and then large $n$,
\begin{equation}\label{eq:spare}
 \E\sum_{\rm blocks}(\min(a,B)-S)\ge c_* n
\end{equation}
with $c_*>0$ independent of $B$. Indeed apply the partition argument
of Lemma~\ref{lem:sample} with words swapped and last visits to rows.
Ignore the two end blocks. For this one offset the bounds before summing
over offsets exclude at most $C\zeta N/B+C\zeta N/(\xi B)$ blocks.
On the compact interval of retained slopes, Lemma~\ref{lem:edge} gives
$\min(a,B)-G(a,B)\ge c'B$. Take $\xi<c'/2$, then $\zeta$ small enough
to retain at least half the blocks with probability tending to one.
All other contributions are nonnegative.

\subsection{The distribution of a block chosen along the path}
For $w$ a multiple of $B$ dividing $n$, put $b=n/w$. Let $P$ be the
average of the $b$ original block laws at this scale. On pairs $(x,y)$
with $|y|=w$ and $|x|$ unrestricted put
$\nu(x,y)=\mu^{|x|}(x)\mu^w(y)$. This measure has mass one at each
first length. For every set $A$,
\begin{equation}\label{eq:pool}
 P(A)\le C\sqrt{w\nu(A)}.
\end{equation}
Indeed let $Z$ count the blocks in $A$. Counting subsets of successes gives
\[
 2^{bP(A)}\le\E 2^Z\le
 \sum_{q=0}^b\binom bq\binom{m+q}q\nu(A)^q
 \le\exp(2\sqrt{b(m+b)\nu(A)}).
\]
Choose the indices and weakly increasing first-word starts in $\{0,\ldots,m\}$.
For fixed feasible lengths the pieces are disjoint, including empty pieces.
Multiply their independent probabilities before dropping the restrictions
on lengths. The last bound follows by keeping the equal-index terms in
the square of the exponential series. Taking logs gives \eqref{eq:pool}.

Each original $x$ has at most $w$ diagonal letters and at most $w$
horizontal runs. Each run misses its facing letter by the tie rule.
Thus at most $3w$ disjoint intervals can each contain the whole alphabet:
each must meet a diagonal or a boundary between runs. In an independent
word of length $a$ partitioned into groups of $s$, each group lists the
alphabet in a prescribed order with fixed positive probability. By the
letter exposure bound applied to the independent group indicators,
at most $3w$ successes have probability $\le e^{-ca}$ for $a>Cw$.
Apply \eqref{eq:pool} for each such length and sum. Editing adds at most
$w$ letters. Hence any average law $Q$ obtained by copying a selection
of the small blocks satisfies, for a fixed $C_0$,
\begin{equation}\label{eq:long}
 \E_Q[(w+|x|)\ind_{\{|x|>C_0w\}}]\le Ce^{-cw}.
\end{equation}

\subsection{Thinning in larger groups}
For any pair law $P$ of this type write
$\mathcal J(P)=\E_P[-\log\nu]-H(P)$, using the appropriate second length.
Conditioning on first length shows $\mathcal J(P)\ge-H(|x|)$.
For the original average law this is at least $-C\log(ew)$:
compare the length law to a geometric distribution on nonnegative integers
of mean $m/b$, using $\E_P|x|\le m/b$ and nonnegative divergence.

Initially copy all $B$-blocks. Each new level uses a common multiple $w$
of the previous width and retains all previous edits in each $w$-block
with probability $r=e^{-C_3w}$, independently over blocks and levels.
Otherwise it restores the original block. At this scale let $Q$ denote
the average law before this thinning and $R=(1-r)P+rQ$ the law after it.
We claim
\begin{equation}\label{eq:contract}
 \mathcal J(R)-\mathcal J(P)\le r\big(\mathcal J(Q)/2+C\log(ew)\big).
\end{equation}
Set $f=\min(r^{-1},\sqrt{Q/\nu})$. Since
$\nu\{Q/\nu>z^2\}\le z^{-2}$, integrating the tail from 1 to $1/r$
in \eqref{eq:pool} gives $\E_R f\le2+C\sqrt w\log(1/r)$.
Choose $C_3>(1+C_0)\log(1/p)$. Then truncation can occur only for
$|x|>C_0w$, and its logarithmic cost is at most
$(w+|x|)\log(1/p)$. By \eqref{eq:long},
\[
 D(Q\Vert R)\ge\E_Q\log f-\log\E_R f
 \ge\mathcal J(Q)/2-C\log(ew).
\]
The first inequality compares $Q$ with the law proportional to $fR$.
Indeed, by expanding the logarithms,
\[
 \mathcal J(R)-\mathcal J(P)=r(\mathcal J(Q)-\mathcal J(P))
 -(1-r)D(P\Vert R)-rD(Q\Vert R).
\]
Use $\mathcal J(P)\ge-C\log(ew)$ to obtain \eqref{eq:contract}.

Let $J_{\rm old},J_{\rm new}$ denote the corresponding costs for the
whole edited pair. The end pieces and the list of blocks determine the
pair, and the canonical path recovers the list. On the original list,
compare its law with the product of the joint end law and $b$ copies of
$P$. Apply to both laws the independent block operations for all levels
through the new one. These operations are local: each subpath is canonical
on its two pieces and the cells determine all finer boundaries.
The reference output has the same end law and $b$ independent copies of $R$.
In the two divergences the block cross entropies sum to $bH(P)$ and
$bH(R)$ because the marginals average to $P$ and $R$. Thus contraction
of divergence gives an entropy increase at least $b(H(R)-H(P))$.
Letter costs add, and the original whole cost is zero. Consequently
\[
 J_{\rm new}\le b(\mathcal J(R)-\mathcal J(P)),\qquad
 b\mathcal J(Q)\le J_{\rm old}+2\log(m+1).
\]
For the second inequality use entropy subadditivity on the previous list
and concavity of entropy for its average block law. The two end lengths
cost at most $2\log(m+1)$ by conditioning on them.
Let $d_0$ be the product of the retention probabilities at all finer
levels, initially one. Substitution gives
\begin{equation}\label{eq:iterate}
 \frac{J_{\rm new}}{rd_0n}\le\frac{J_{\rm old}}{2d_0n}
 +\frac{C\log(ew)}{wd_0}+\frac{C\log(en)}{nd_0}.
\end{equation}

\subsection{What the selected positions reveal}
Let $d$ be the final retention probability, the product of all the $r$'s.
Let $S_0$ be the set of original first-word positions in retained $B$-blocks.
Then $\E|S_0|\le dm$. For any prescribed $\chi,\omega>0$ we can achieve
\begin{equation}\label{eq:mask}
 J_{\rm final}\le\chi dn,\qquad I(S_0;X,Y)\le\omega dn.
\end{equation}
To prove the second bound, record the nonempty enabled first-word intervals
from the coarsest level down, only inside enabled parents. Start with the
whole first word. Do not record second-word indices. Given the words,
distinct nonempty children have distinct starts. Empty children have no
nonempty descendants. Thus the record has the independent coin probabilities
at the possible nonempty children and determines $S_0$.

Compare with a word-independent record. At the level of width $w$ mark
each parent position independently with probability $r/w$. At each mark
draw a positive geometric length of mean $w$. Send invalid records to a
failure symbol without renormalizing. A retained interval of length $a$
contributes at most $2\log w+2a/w$ to the log likelihood ratio, since
its reference probability is $(r/w^2)(1-1/w)^{a-1}$. An unretained
possible child contributes $\log((1-r)/(1-r/w))\le0$. Each other position
costs at most $2r/w$. Before thinning there are at most $n/w$ children
of total length at most $m$. Their parents are enabled with probability
$d/(rd_0)$. Averaging gives a cost at most $Cdn\log(ew)/(wd_0)$ at this
level. The sum bounds the information by the chain rule: expected divergence
from a fixed reference equals information plus marginal divergence.

Initially the whole cost divided by $n$ is bounded by a constant since
the first length is at most $m+n$. Choose enough levels that repeated
halving brings this bound below $\chi/2$. At level $j\ge1$ choose $w$
large enough that the middle error in \eqref{eq:iterate} is below $\chi/8$
and the record cost divided by $dn$ is below $2^{-j}\omega$.
Only then set $r$. Finally take $n$ a sufficiently large multiple of
the last width that each last error is below $\chi/8$. Summing the
geometric series proves \eqref{eq:mask}.

\subsection{Returning to exact product marginals}
We use a coupling fact. A law $P$ on $a$ letters can be coupled to
$\mu^a$ with expected Hamming distance at most $\sqrt{aD(P\Vert\mu^a)/2}$.
At each step match the common mass of the next conditional letter and
$\mu$ given both pasts, then draw from the disjoint remainders.
The mismatch probability is the total variation distance. Collapse to
the event where the first law exceeds the second. Divergence cannot
increase, and binary divergence has second derivative at least four in
its first parameter, with zero value and derivative at equality.
Thus divergence dominates twice squared total variation. Sum by the
chain rule and Cauchy--Schwarz.

Let $A$ list the original first lengths of all $B$-blocks and both ends.
Counting weak compositions gives
$H(A)\le\log\binom{m+n/B+1}{n/B+1}\le C(n/B)\log(eB)$.
Independence implies $I(Y;X,A)\le H(A)$. Conditional on $X,A$, couple
$Y$ to a product word $Y^*$ independent of $X,A$. The expected discrepancy
is at most $Cn\sqrt{\log(eB)/B}$ by the coupling fact and Jensen's inequality.
Draw all retention coins independently afterwards.
Keep the exterior of $S_0$ in a word $U_0$. Fill each retained first piece
of length $a$ with the first $\min(a,B)$ corresponding letters of $Y^*$,
padding with fresh independent letters. Given $X,A$ and the coins the
fills have product law, hence also given $S_0$ and its exterior.

Write $X'$ for the edited variable-length word and
$\Delta(x,u)=|x|-\operatorname{LCS}(x,u)$. This loss bounds
$F(x,y)-F(u,y)$ by deleting unmatched positions. It satisfies the triangle
inequality by intersecting the two retained sets in the middle word.
In each retained nonempty piece the copied suffix and the fill share at
least $\min(a,B)-j$ indices before discrepancies. The score gain there
is $B-j-S$, and the loss is at most $B-\min(a,B)$ plus discrepancies.
Empty pieces contribute zero. Each piece is retained with probability $d$
even given $X,Y,Y^*$. Therefore \eqref{eq:spare} gives
\[
 \E[F(X',Y)-F(X,Y)-\Delta(X',U_0)]
 \ge dn\left(c_*-C/B-C\sqrt{\log(eB)/B}\right).
\]

Given the mask and exterior, couple the product fills to the original
conditional law of the selected letters. Use the coupling kernel given
the existing fills. The resulting word $T$ has marginal law $\mu^m$.
The mean conditional divergence from product is at most $I(S_0;X)$:
for each mask factor the divergence of the conditional whole word from
$\mu^m$ into exterior and conditional interior costs. Hence
\[
 \E\Delta(U_0,T)\le\sqrt{\E|S_0|\, I(S_0;X)/2}\le Cdn\sqrt\omega.
\]
Lastly draw $U$ from the law of $T$ given $X'$ alone, independently of
$Y$ given $X'$. This preserves the mean loss from $X'$ and the marginal
of $T$. For large $B$ and small $\omega$ the triangle inequality gives
$\E F(U,Y)\ge M(m,n)+c_*dn/2$. The last draw also gives
\[
 I(U;Y)\le I(X';Y)\le J_{\rm final}+\log(m+n+1).
\]
Indeed the whole cost equals mutual information plus the two marginal
costs, and the variable-length marginal costs at least minus its length entropy.

\begin{proof}[Completion of Lemma~\ref{lem:couple}]
Choose $\chi$ before the levels so that
\[
 2\chi\max J\le\eta c_*\min J/64.
\]
Set $g=c_*d\min J/64$, as small as desired by increasing the first width.
Fix a sufficiently large multiple $n_0$ of the last width. Uniformly
over the enlarged slope interval, \eqref{eq:shape} and the preceding
bounds give mean at least $G(m,n_0)+c_*dn_0/4$ and information at most
$2\chi dn_0$. Concatenate $\lfloor v/n_0\rfloor$ independent such pairs,
rounding the cumulative first lengths $jn_0k/v$ down. The block slopes
remain in the enlarged interval for large $n_0$. Complete both tails
independently. The marginals are exact products. Information adds to at
most $2\chi dv\le\eta gk$. By homogeneity and unit sensitivity the sum
of the block means exceeds $G(k,v)$ by at least
\[
 c_*d(v-n_0)/4-v/n_0-n_0\ge8gk
\]
for sufficiently large $n_0$ and then large $k$. The two deductions cover
rounding and the uncounted tail. Each independent score lies in $[0,n_0]$.
The exposure bound applied to their sum after division by $n_0$ gives
probability at most $e^{-ck}$ of losing $4gk$. Concatenation only improves
the score.
\end{proof}
\section{How many rows can a nearly optimal path visit?}
We adapt Deng's window tests and repeated visits to columns~\cite{Deng}.
For a column $i$ let $A_i(u)$ consist of the rows $j$ for which some
path through $(i,j)$ scores at least $F-u$. Call such a row accessible.
The path can depend on the row. Many widely separated accessible rows
give many opportunities to improve the same fresh block. The prices
rule this out at most starts. We must justify this argument even when
the words determine the locations and sizes of all the windows tested.

\begin{proposition}\label{prop:cuts}
Fix $a,C>0$. For some constant $A$ and every event $E$,
\[
 \frac1N\E\left[\ind_E\#\{i:|A_i(Ct)|\ge e^{at}\}\right]
 \le o_t(1)\Prob(E^{[At]})+O_t(N^{-1})
\]
for large integers $t$ and then sufficiently large $N$.
\end{proposition}

Choose $128\eta(C+2)<a/10$. Take $g<1$ from Lemma~\ref{lem:couple}
so small that $gk\le\gamma\lfloor\delta k\rfloor/2$ for large $k$.
Put
\[
 u=Ct,\quad k=\lceil(C+1)t/g\rceil,\quad L=\lceil e^{at/10}\rceil,
 \quad w_0=L^4.
\]
Thus $u\le gk$ and $\log L\ge128\eta gk$ for large $t$.
Call a start exceptional if a price fails or $|B_k-F|\ge gk$.
Lemma~\ref{lem:price} with $\tau=g/2$ controls their number.
Below, positive constants in exponential bounds can depend on $g$ but not on $t$.

\subsection{Choosing among independent pieces}
Take $L/2\le b\le L$ independent product words $V_j$ of fixed lengths
$v_j\in kJ$. For a fresh $W$ of length $k$ put
$Z_j(W)=F(W,V_j)-G(k,v_j)$. We claim that except with probability
$e^{-cbk}$ over the pieces,
\begin{equation}\label{eq:max}
 \E_W\max_j Z_j(W)\ge3gk-\sqrt{k\log(2)/2}.
\end{equation}
Let $q_j$ be the density of the coupling relative to the independent
product. Keep its value only where $q_j\le\sqrt L$ and $Z_j\ge4gk$,
setting it to zero elsewhere to obtain $\psi_j$. The deleted mass is at most
\[
 e^{-ck}+2(\eta gk+1/e)/\log L<1/16,
\]
since $x\log x\ge-1/e$. Each partial integral of $\psi_j$ is at most
one by the exact marginals. For fixed $W$ the average
$R(W)=b^{-1}\sum_j\psi_j(W,V_j)$ has mean at most one and variance
at most $\sqrt L/b$ since $\psi_j^2\le\sqrt L\psi_j$.
Thus $\E\E_W|1-R|\le1/16+\sqrt{\sqrt L/b}\le1/8$.

To get an exponential tail, let $r$ rise linearly from zero at $3gk$
to one at $4gk$, constant outside. Maximize
$\E_W\sum_j\lambda_j(W)r(Z_j(W))$ over nonnegative weights with
$\sum_j\lambda_j(W)\le1$ and $\E_W\lambda_j\le1/b$.
The weights $\psi_j/(b\max(1,R))$ attain $\E_W\min(1,R)$,
so the optimum has mean at least $7/8$. Changing a letter of $V_j$
changes the optimum by at most $1/(bgk)$ since the feasible set is fixed.
The exposure bound on $O(bk)$ letters puts the optimum above $1/2$
except with probability $e^{-cbk}$. Then $\max_j Z_j\ge3gk$ with
$W$-probability at least $1/2$. The one-sided exposure bound on the
$k$ letters of $W$ gives \eqref{eq:max}.

\subsection{A test on fixed windows}
Fix an integer $D$ to be specified below. Take a window of $w\ge w_0$
letters of $X$ and $L$ disjoint windows of $Dw$ letters of $Y$.
We show that, except on a failure event of probability at most $e^{-cw}$
depending only on these letters, the following implication holds.
If $L$ paths of deficit at most $u$ cross the first window, each within
its own second window, then at least $w/2$ of the starts in the first
window are exceptional.

Work with one residue class of full block starts modulo $k$. Assign
any subset of its $q\le w/k$ starts to ordered disjoint pieces in a
second window. Allow gaps and empty pieces. There are at most
$2^q\binom{Dw+2q}{2q}$ assignments by padding omitted starts with empty
pieces at the preceding endpoint. The logarithm is $O(w\log(2k)/k)$.
For an assigned pair $(U,V)$ with $v=|V|$, require
\[
 F(U,V)\le G(k,v)+gk/4,\qquad
 f_z(V)\ge G(z,v)-gk/4\quad(z=h,l).
\]
If more than $w/(16k)$ pairs fail, one of the three sums of absolute
errors exceeds $gw/192$. Replacing shapes by means costs $o_k(1)w$
by \eqref{eq:shape}, since $\sum v\le Dw$ and first lengths are comparable
to $k$. For each choice of signs the centered sum has unit sensitivity
on at most $(D+1)w$ letters by disjointness. Its exponential tail at
deviation $gw/384$ absorbs the assignment count, $2^q$ signs and $kL$
choices of residue and window, since $\log(kL)=o(w)$.

Next restrict all assigned lengths to $kJ$. For any fixed assignments
in all windows, test \eqref{eq:max} at starts with at least $L/2$ pieces.
Distinct starts in the residue class use disjoint second letters.
The probability of more than $w/(8k)$ failures is at most
$2^q\exp(-cLw/16)$. This absorbs the $k$ residues and the simultaneous
assignment count $\exp(O(Lw\log(2k)/k))$. These two uniform tests define
the promised failure event by failure of either test.

Cut the traversals at first arrival in each column, starting at the
specified entry vertex. Summing inaccuracies over residues and paths
leaves at most $w/8$ starts with fewer than $L/2$ accurate pieces among
the full starts. At price-good starts the slope test after
Lemma~\ref{lem:price} puts every accurate piece in $kJ$. Delete inaccurate
pieces and all assignments at price failures. The second test permits
these deletions and loses at most $w/8$ further starts. For each remaining
price-good start use the best path for each realization of $W$.
Replacing its segment gives
\[
 B_k-F\ge-u-gk/4+\E_W\max_j Z_j(W)
 \ge-u-gk/4+3gk-\sqrt{k\log(2)/2}>gk.
\]
Allowing for $k-1$ incomplete starts proves the implication.

\subsection{Moving between columns}
For a cut in either word let $R$ be one plus the largest length of an
adjacent interval on either side containing fewer than $c_0$ times its
length disjoint copies of the whole alphabet as intervals. Here a copy
means an interval containing every letter. Use zero for the empty maximum.
Counting complete groups of $s$ consecutive letters as in \eqref{eq:long}
and summing the exponential tails over lengths gives
$\Prob(R>z)\le C_1e^{-c_1z}$ for sufficiently small $c_0>0$.
Fix $D\ge3/c_0$ integral.

From an accessible vertex continue optimally forward or backward,
preferring a diagonal on ties. This preserves accessibility along the
continuation. Stop immediately after consuming $h'$ first letters.
The $v$ second letters consumed consist of at most $h'$ diagonal letters
and at most $h'$ skip runs. Each run misses the facing letter, since
equal letters force a diagonal under this rule. Thus at most $3h'$
disjoint complete intervals can occur, by counting diagonal letters and
run boundaries. Consequently $v\le\max(Dh',R_Y(j))$ from row $j$.
If neither boundary row is accessible at the destination, the second
word cannot run out. In reverse roles there are at most $v+1$ skip runs
and $v$ diagonal letters. A complete interval avoiding the diagonal
letters must cross one of at most $v$ boundaries between runs.
Thus there are at most $3v$ disjoint complete intervals.
Thus $v\ge h'/D$ if $h'\ge R_X(i)$ from column $i$.

Fix a row $j$ with $R_Y(j)\le H$. Consider columns with $R_X\le H$
where $j$ is accessible, neither boundary row is accessible, and there
are not $r$ accessible rows separated pairwise by at least $d'$.
Their number is at most
\begin{equation}\label{eq:hull}
 C_2^r(d'+H+1).
\end{equation}
Indeed split their hull into $Q>8D^2$ equal bins, then split the occupied
hull in each bin until its diameter $T$ is at most $8D(d'+H+1)$.
For a fixed target column on a branch, move from the farther endpoint
of each split hull at row $j$ to the target. The resulting accessible
row has distance from $j$ between $T/(2D)$ and $DT$. If the branch
splits again, its next split diameter satisfies $8D(d'+H+1)<T'\le T/Q$.
Thus $\max\{DT',H\}=DT'\le DT/Q$, leaving a gap greater than $d'$.
Thus each branch has fewer than $r$ splits. Counting at most $Q^r$
terminal bins proves \eqref{eq:hull}.

\subsection{Selecting the windows after observing the words}
We now prove Proposition~\ref{prop:cuts}. Discard the first and last
$k$ columns and columns with price failures at $i$ or $i-k$.
Neither boundary row is accessible in a remaining column: at row zero
the preceding block uses an empty piece, and at row $n$ the following
block does. The slope test excludes both, since empty pieces satisfy
the accuracy inequalities exactly.

In each remaining column with at least $e^{at}$ accessible rows choose
the largest integer $w$ admitting $L+1$ of them separated by $4Dw$.
Then $w_0\le w\le n/(4DL)$: otherwise at the lower end a maximal packing
of at most $L$ rows covers at most $L(8Dw_0+1)<e^{at}$ rows.
Keep $L$ separated rows with forward space $Dw$, dropping the highest.
Also choose at most $L$ centers covering all accessible rows within
$8Dw$, by a maximal packing at separation $8Dw$ and maximality of $w$.
Pad the list by repetitions. Discard columns without $w$ first letters
ahead, losing at most $n/(4DL)+1$ columns.

Discard columns with $R_X(i)>w_0$ or with any accessible $j$ satisfying
$R_Y(j)>w$. For the latter apply \eqref{eq:hull} at each scale $w<R_Y(j)$
with $H=R_Y(j)$, $d'=8Dw$, $r=L+1$, after the first discard.
Summing over scales bounds both losses together by
\[
 C_3^L\sum_{Z=X,Y}\sum_{j=0}^{|Z|}R_Z(j)^2\ind_{\{R_Z(j)>w_0\}}.
\]
Its expectation is $o_t(N)$ by the exponential tail and $w_0=L^4$.
In fact the same order holds outside probability $O_t(N^{-2})$.
Restrict the radius tests to lengths at most $B=\lceil C_4\log N\rceil$.
For large $C_4$ any change has probability $O(N^{-3})$ by a union bound.
The truncated sum without the prefactor has sensitivity $O(B^3)$,
since one letter affects $O(B)$ terms of size $O(B^2)$.
For fixed $t$ the exposure bound at deviation $N/L$ after including
the prefactor gives $2\exp(-c_tN/B^6)$, as required.

Each retained column now gives $L$ traversals by the upper displacement
bound. The chosen windows depend on the input, so the fixed-window
probability alone does not suffice. Fix $w$. By \eqref{eq:hull} with
$H=w$, a given row starts a second window in at most $C_5^Lw$ columns.
One test overlaps at most $2w$ others in first letters and at most
$L(2Dw+1)C_5^Lw$ others in second letters. Greedy removal thus selects
at least the number of failing columns divided by $C_6^Lw^2$ disjoint
failures.

For $r$ such failures list the columns in order and record the $L$ starts
and $L$ centers at each. All these rows are accessible and have radius
at most $w$, including the centers. Across a gap $h'$ each later row moves backward
to an accessible row in the preceding column within $Dh'+w$.
It therefore lies within $Dh'+(1+8D)w$ of a preceding center.
For the first list put $h'=N+1$. The gaps sum to at most $2N+1$.
By the arithmetic-geometric mean inequality the number of descriptions is at most
\[
 \binom{m+1}{r}\prod_{h'}[C_7 L(h'+w)]^{2L}
 \le [C_8 LwN/r]^{3Lr},
\]
where the product bound uses the largest product over possible gap lists.
For each description require only the disjoint fixed-window failures,
not the rule that chose them. Their joint probability is at most $e^{-cwr}$.

For $w\le(6L/c)\log N$ take $r=\lceil N e^{-cw/(12L)}\rceil\ge\sqrt N$.
The logarithm of the count is at most $cwr/2$, since
$3L\log(C_8Lw)\le cw/4$ for $w\ge L^4$ and large $L$.
For larger $w$ take $r=1$. Now $3L\log N<cw/2$, so the logarithm
of the count is at most $3cw/4$. The remaining probability is at most
$e^{-cw/4}$, summing to $O(N^{-3L/2})$. The smaller scales together
cost $O_t(N^{-2})$ by $r\ge\sqrt N$. Outside these exceptions the
fraction of failing columns is at most
\[
 \sum_{w\ge L^4}C_6^L w^2e^{-cw/(12L)}=o_t(1),
\]
by absorbing the prefactor into half the exponential and summing a
geometric series.

For the passing columns repeatedly take the leftmost uncovered column
and its forward half-open interval of $w$ starts. These disjoint intervals
cover all passing columns, and each contains at least $w/2$ exceptional
starts. Thus twice the total exceptional count suffices. The deterministic
fraction losses multiply $\Prob(E)$, and the probability exceptions cost
$O_t(N^{-2})$ after normalization. Apply Lemma~\ref{lem:price} to all
exceptional starts, including the initial price discards. Since $k=O(t)$,
the enlargement uses only $O(t)$ edits regardless of $w$. This proves
Proposition~\ref{prop:cuts}.

\section{The planted run}
\begin{lemma}\label{lem:select}
Fix a column $i$. For each row $j$ let $D_j$ depend on a specified set
of at most $b$ letters and have probability at most $\alpha$. Then
\[
 \Prob\{E,\ |A_i(u+4b)|<M',\ D_j\text{ for some }j\in A_i(u)\}
 \le\alpha M'\Prob(E^{[b]}).
\]
\end{lemma}
\begin{proof}
Let $H_j$ say that some completion of those letters gives $E$, the
stated cap and $j\in A_i(u)$. Do not require $D_j$ in the completion.
Then $H_j$ is independent of $D_j$. Changing $b$ letters changes the
deficit of every path by at most $2b$. Thus on $H_j$ the actual input
belongs to $E^{[b]}$, and its $A_i(u+2b)$ contains $j$ and is contained
in the completing input's $A_i(u+4b)$. All successful completions bound
the same intermediate set, even when the completions differ. Hence
$\sum_j\ind_{H_j}\le M'\ind_{E^{[b]}}$. Sum $\Prob(H_j\cap D_j)$.
\end{proof}

The enlargement cannot generally be dropped. On $E=\{X=Y=a_*^n\}$
the best score through $(i,j)$ is $n-|i-j|$. Let $D_j$ require the
next $t$ letters of $Y$ to exist and equal $a_*$. For $i\le n-t$,
row $i$ qualifies at tolerance zero and $|A_i(4t)|\le8t+1$.
Without enlargement the lemma with $M'=8t+2$ would give
$1\le(8t+2)p^t$ for all $t$.

\begin{proof}[Proof of Proposition~\ref{prop:plant}]
Use the prices at $k=t$. The shape satisfies, for some $c>0$,
\[
 G(1,r)\ge\beta\min(1,r)+(1-\beta)pr+c\qquad(r\in J).
\]
At $r=1$ the expected diagonal score meets or exceeds the benchmark because
$\sum_a\mu(a)^2\ge p$. Two alternating words of opposite phases on
two distinct symbols occur with positive probability for any length
$q>1/(1-\beta)$. Shifting one word by one place earns
$q-1>\beta q$. This gives strict improvement by superadditivity.
At $1/s$ and $s$ saturation gives weak domination since $p\le1/s$.
Concavity on the two affine pieces gives the uniform gap on $J$.

Choose $\xi>0$ with $4\xi<c$ and $4\xi t<\gamma d$ for large $t$.
Mark row $j$ if some available prefix $V$ after it of length $v\le st$
contains more than $pv+\xi t$ copies of $a_*$, or satisfies
$f_q(V)<G(q,v)-\xi t$ for some $q\in\{h,t,l\}$.
For fixed $j$ this has probability at most $C'e^{-bt}$ for some $b>0$.
Indeed \eqref{eq:shape} gives uniform mean errors $o(t)$, and the
letter exposure bound absorbs the $O(t)$ tests. Empty pieces cannot fail.
Apply Lemma~\ref{lem:select} with $st$ letters, $u=2t$ and cap $e^{bt/2}$.
Below the cap the cost at each column is at most
$C'e^{-bt/2}\Prob(E^{[st]})$. Proposition~\ref{prop:cuts} handles the
remaining columns at tolerance $(2+4s)t$.

An optimal planted path has original deficit at most $2t$. Its segment
across the run starts at an accessible row and earns $S$ against a piece
$V$ of length $v$. Keeping the exterior gives $B_q\ge F_i-S+f_q(V)$.
Exclude marked accessible rows, price failures and $B_t>F+\xi t$.
For $v<r_-t$ take $q=h$. By \eqref{eq:ends}, $S\le v$ and
$f_h(V)\ge v-\gamma d-\xi t$. For $v>r_+t$ take $q=l$.
Here $S\le t$ and $f_l(V)\ge l-\gamma d-\xi t$ by using only the first
$\lfloor r_+t\rfloor$ letters and monotonicity. Both prices give
$F-F_i\ge2\gamma d-\xi t$. Otherwise
\[
 S\le\beta\min(t,v)+(1-\beta)(pv+\xi t).
\]
Use $q=t$ and the shape gap to get $F-F_i\ge(c-3\xi)t$.
Thus a fixed $\kappa>0$ works outside the excluded starts.
Lemma~\ref{lem:price} controls the last two exclusions. Since $M\asymp N$
and every enlargement has radius $O(t)$, this gives \eqref{eq:plant}.
\end{proof}
\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}